\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\TW}{\mathrm{TW}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\sus}{\mathcal S^r}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Gph}{\mathcal B}
\newcommand{\SL}{\operatorname{SL}}
\hypersetup{pdftitle={Tur\'an and multicolour Ramsey bounds for suspensions of even cycles},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Extremal hypergraphs and finite groups},
 pdfkeywords={suspensions, even cycles, Turan numbers, multicolour Ramsey numbers, links, finite groups}}
\title{\bfseries Tur\'an and multicolour Ramsey bounds\\for suspensions of even cycles}
\begin{document}
\maketitle
\vspace{-2.3em}
\begin{abstract}
How many edges can a uniform hypergraph have if a prescribed even
cycle is absent from every graph obtained by fixing all but two
vertices of an edge? We lift dense bipartite graphs to hypergraphs
in which all nonempty links have the same form. This improves the
general lower bounds for suspensions of even cycles. We then use
one coordinate of a group product to encode the positions of the
vertices in an edge. This gives colourings of complete hypergraphs
and determines the order of the multicolour Ramsey numbers for
suspensions of the six-cycle and the ten-cycle.
\end{abstract}

\section{Introduction}\label{sec:intro}

A single graph with no short cycles can have many edges. Using a
copy of that graph as the link of \emph{every} vertex of a triple
system poses an extra constraint. If the link at $x$ contains
$yz$, then the links at $y$ and $z$ must contain $xz$ and $xy$,
respectively. We arrange this consistency by writing the edge test
as a product in a finite group. The order of multiplication matters,
which creates a second problem when we pass to Ramsey colourings.

Throughout, graphs and hypergraphs are finite and simple. We fix
the uniformity $r\ge3$ and an integer $\ell\ge2$. The
\emph{suspension} $\sus F$ of a graph $F$ adds the same $r-2$ new
vertices to every edge of $F$. In an $r$-graph, the link of an
$(r-2)$-set $D$ consists of the pairs $xy$ disjoint from $D$ for
which $D\cup\{x,y\}$ is an edge. Thus a copy of $\sus F$ is
equivalent to a copy of $F$ in some link. We impose no restriction
on which vertices play these roles.

Write $\ex_r(n,\sus F)$ for the largest number of edges in an
$n$-vertex $r$-graph containing no $\sus F$. Write $R_c(\sus F)$
for the least $n$ such that every $c$-colouring of the $r$-subsets
of an $n$-set contains a monochromatic $\sus F$. Constants in
asymptotic notation may depend on $r$ and $\ell$.

The same parameter describes both lower bounds. Put
\[
 a_\ell=
 \begin{cases}
  \ell & \text{if }\ell\in\{2,3,5\},\\
  8 & \text{if }\ell=7,\\
  \lceil 3(\ell-1)/2\rceil & \text{otherwise}.
 \end{cases}
\]
The first bound transfers the edge count of the underlying graph
to every uniformity.

\begin{theorem}\label{thm:turan}
For fixed $r\ge3$ and $\ell\ge2$,
\[
             \ex_r(n,\sus C_{2\ell})
                   =\Omega\bigl(n^{r-1+1/a_\ell}\bigr).
\]
\end{theorem}

The second bound uses a colouring of all $r$-sets of a single
vertex set. The colouring assigns a colour to every edge, including those
that would repeat a class in a fixed partition.

\begin{theorem}\label{thm:ramsey}
For fixed $r\ge3$ and $\ell\ge2$,
\[
             R_c(\sus C_{2\ell})
                   =\Omega\bigl(c^{a_\ell/(a_\ell-1)}\bigr).
\]
\end{theorem}

To see where these powers are sharp, consider an $r$-graph with no
$\sus C_{2\ell}$. Each link has $O(n^{1+1/\ell})$ edges by the
even-cycle theorem of Bondy and Simonovits~\cite{BS}. Each hyperedge
occurs in $\binom r2$ links. Summing over the $\binom n{r-2}$ links,
then applying the bound to a largest colour class, gives
\[
 \ex_r(n,\sus C_{2\ell})=O(n^{r-1+1/\ell}),\qquad
 R_c(\sus C_{2\ell})=O(c^{\ell/(\ell-1)}).
\]
In particular, Theorem~\ref{thm:ramsey} gives two sharp orders.

\begin{corollary}\label{cor:sharp}
For every fixed $r\ge3$,
\[
       R_c(\sus C_6)=\Theta(c^{3/2}),\qquad
       R_c(\sus C_{10})=\Theta(c^{5/4}).
\]
\end{corollary}

\paragraph{Comparison with earlier bounds.}
For four-cycles, Mubayi~\cite{Mubayi} proved the extremal order.
Lazebnik and Mubayi~\cite[Theorem~2]{LM} obtained the stronger
asymptotic formula $R_c(\sus C_4)\sim c^2$, using the prime-power
lower bound and monotonicity. For six-cycles, Mukherjee~\cite{Muk}
proved the extremal order for triples. Liu~\cite[Theorem~4]{Liu}
established the extremal orders for both six- and ten-cycles in
every uniformity. Our new conclusion in these two cases concerns
Ramsey numbers.

For the remaining lengths, Liu~\cite[Proposition~3]{Liu} recorded
a general lower bound with exponent $r-1+1/(2\ell-1)$. For $C_8$
and $r=3$, Mukherjee~\cite[Theorem~1.2]{Muk} had already obtained
the stronger exponent $2+1/5$. Table~\ref{tab:comparison} makes
this exception explicit. For instance, the gain above $r-1$ for
$C_{14}$ increases from $1/13$ to $1/8$, using a graph exponent
known since the work of Terlep and Williford~\cite{TW}.

\begin{table}[ht]
\centering
\small
\caption{Lower bounds for suspensions. The two middle columns give
the denominator $a$ in the Tur\'an exponent $r-1+1/a$. The last
column gives the Ramsey exponent obtained here.}
\label{tab:comparison}
\begin{tabular}{@{}lccc@{}}
\toprule
Cycle and range & Earlier $a$ & $a_\ell$ & Power of $c$\\
\midrule
$C_4$ \cite{Mubayi,LM} & 2 & 2 & 2\\
$C_6$, $C_{10}$ \cite{Muk,Liu} & $\ell$ & $\ell$ & $\ell/(\ell-1)$\\
$C_8$, $r=3$ \cite{Muk} & 5 & 5 & $5/4$\\
$C_8$, $r\ge4$ \cite{Liu} & 7 & 5 & $5/4$\\
$C_{12}$ \cite{Liu} & 11 & 8 & $8/7$\\
$C_{14}$ \cite{Liu} & 13 & 8 & $8/7$\\
$C_{2\ell}$, $\ell\ge8$ \cite{Liu} & $2\ell-1$ &
 $\lceil3(\ell-1)/2\rceil$ & $a_\ell/(a_\ell-1)$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Plan of the paper.}
Section~\ref{sec:product} explains why an ordered product gives
the desired links. Section~\ref{sec:colour} turns this construction
into a colouring by making a vertex's position recoverable from
its colour. Sections~\ref{sec:mat}--\ref{sec:tw} supply the groups,
and Section~\ref{sec:finish} proves the two bounds.
Appendix~\ref{sec:coords} identifies the matrix model with components
of the Lazebnik--Ustimenko graphs.

\section{A product that fixes all the links}\label{sec:product}

Let $H$ be a finite group and $S\subseteq H$. The bipartite graph
$\Gph(H,S)$ has two copies of $H$ as its classes. A vertex $x$ in
the first is adjacent to a vertex $y$ in the second when $xy\in S$.
No symmetry of $S$ is required.

\begin{proposition}\label{prop:product}
Let $F$ be a graph without isolated vertices. If $\Gph(H,S)$
contains no $F$, then, for every $r\ge3$, there is an $r$-partite
$r$-graph on $r|H|$ vertices with $|S||H|^{r-1}$ edges and no
copy of $\sus F$.
\end{proposition}

\begin{proof}
Take $r$ disjoint copies of $H$. In the order of the classes,
declare a tuple to be an edge when
\begin{equation}\label{eq:product}
                         x_1x_2\cdots x_r\in S.
\end{equation}
The first $r-1$ entries and the product determine the last entry
uniquely. This gives the stated edge count.

An $(r-2)$-set meeting a class twice has empty link. Otherwise
there are two free classes. Calling their variables $x,y$ in that
order, the link condition is $A x B y C\in S$, for fixed group
elements $A,B,C$. The bijections
\[
                         x\longmapsto A x B,\qquad
                         y\longmapsto y C
\]
identify the link on those classes with $\Gph(H,S)$. All other
vertices in the link are isolated. Thus no link contains $F$.
\end{proof}

For example, with four classes and the first and third entries
fixed, the test is $x_1 x x_3 y\in S$. Both fixed factors can be
absorbed into the coordinate $x$, without commuting any factors.
This is why the construction works for a nonabelian group.

We obtain such product tests from incidence geometries. An action
is \emph{regular} on a set if for each ordered pair of its elements
there is exactly one group element taking the first to the second.

\begin{lemma}\label{lem:regular}
Suppose that a group $H$ acts by automorphisms of a bipartite
graph, regularly on the points and regularly on the lines.
Fix a point $P_0$ and a line $L_0$, and put
\[
                 S=\{s\in H:P_0\text{ is incident with }sL_0\}.
\]
Then the graph is isomorphic to $\Gph(H,S)$.
\end{lemma}

\begin{proof}
Label the points by $x\mapsto x^{-1}P_0$ and the lines by
$y\mapsto yL_0$. Applying $x$ to both objects shows that their
incidence is equivalent to $xy\in S$.
\end{proof}

\section{Recovering a vertex's position from the colour}\label{sec:colour}

In a complete hypergraph, putting the vertices of each edge in
increasing order does not give a consistent position to any one
vertex. A direct remedy would use a family of partitions to separate
all the edges, at a cost that grows with the number of vertices.
Instead, we choose a colour that tells us where each vertex goes.
Part of the colour is already needed to correct a sum of labels.
The same data will distinguish the positions.

\subsection{A transfer lemma for sums}

We state the lemma for an arbitrary forbidden $r$-graph $J$ without
isolated vertices. Let $p$ be prime, $q=p^e$, $k=\F_q$, and let
$g,b$ be positive integers. In each of $r$ classes a vertex has
coordinates $(u,\alpha)\in k^g\times k^b$. For each of $B$ indices
$\nu$, take a set of admissible tuples in $(k^g)^r$ and a function
$T_\nu$ from this set to $k^b$. Let $\mathcal H_\nu$ consist of the
edges with admissible tuple and
\begin{equation}\label{eq:sum}
                         \sum_{i=1}^r\alpha_i
                               =T_\nu(u_1,\ldots,u_r).
\end{equation}
The order in this equation is the order of the vertex classes.

\begin{proposition}[Transfer for sums]\label{prop:transfer}
Suppose every ordered tuple in $(k^g)^r$ is admissible for some
index and each $\mathcal H_\nu$ contains no copy of $J$.
Put $s=r-1$ and $D=(g+b-1)\binom r2+1$. If $q\ge D$ and $eb\ge s$,
the complete $r$-graph on $q^{g+b}$ vertices admits a colouring
with no monochromatic $J$ and at most
\[
 C B q^b\quad\text{colours},\qquad
 C=D\,(p^s)_r\left(p\,r(r-1)\left\lceil\frac{2sg}{b}\right\rceil\right)^s,
\]
where $(z)_r=z(z-1)\cdots(z-r+1)$.
\end{proposition}

\begin{proof}
We construct a cover by $J$-free colour classes. At the end, each
edge can take any one colour that covers it.

\paragraph{Separating the first coordinates.}
Take the single vertex set $k^{g+b}$. Fix $D$ invertible linear
changes of coordinates such that, for every edge, at least one of
these changes gives distinct first coordinates $u_1,\ldots,u_r$
in $k^g$. To do this, view each vertex as the coefficient vector of
a polynomial of degree at most $g+b-1$. At each of $D$ distinct
field elements, use evaluation as the first scalar coordinate and
extend it to a basis of the dual space. Two distinct vertices agree
at at most $g+b-1$ evaluations, so the union of the bad evaluations
over all pairs of an edge misses at least one choice.

\paragraph{Splitting the label.}
Fix an additive identification
\[
                    k^b\simeq\bigoplus_{j=1}^{s}K_j,\qquad
                    K_j=\F_{p^{m_j}},
\]
where the positive integers $m_j$ sum to $eb$ and differ by at
most one. For each $j$, choose a nonzero $\F_p$-linear form
$\lambda_j:K_j\to\F_p$ and $\delta_j$ with $\lambda_j(\delta_j)=1$.
Fix a list of $\lceil eg/m_j\rceil$ maps $k^g\to K_j$ that together
distinguish any two elements of $k^g$. One can simply split the $eg$
scalar coordinates over $\F_p$ into blocks of size $m_j$, padding
the last block with zeros.

\paragraph{What a colour records.}
A colour $\kappa$ chooses a change of coordinates, an index $\nu$
and, for every $j$, a map $h_j$ from the list, distinct positions
$i_j,k_j$ in $[r]=\{1,\ldots,r\}$, a scalar $d_j\in\F_p$ and a
multiplier $c_j\in K_j$. With these choices, the signature of a
vertex in the chosen coordinates is
\[
              \sigma_\kappa(u)
                      =\big(\lambda_j(c_j h_j(u))\big)_{j=1}^s.
\]
The last item of the colour is an ordered list of $r$ distinct
signatures $\sigma_1,\ldots,\sigma_r$ in $\F_p^s$. Such lists exist
since $p^{r-1}\ge r$.

A vertex with signature $\sigma_i$ is assigned position $i$.
Vertices whose signatures are not on the list are unused. Define
\[
 \psi_\kappa(u,\alpha)=(i,u,\alpha+\Delta_i(u)),\qquad
 (\Delta_i(u))_j=
 \begin{cases}
 c_j h_j(u)-d_j\delta_j & \text{if }i=i_j,\\
 -c_j h_j(u) & \text{if }i=k_j,\\
 0 & \text{otherwise}.
 \end{cases}
\]
This map is injective on the vertices assigned a position. Its
image records the position and $u$, which determine the translation
to undo, and the original coordinate change is invertible.
The colour covers an edge if its vertices occupy all $r$ positions
and their images form an edge of $\mathcal H_\nu$. Consequently
the entire colour class embeds in $\mathcal H_\nu$, so it
contains no $J$.

\paragraph{Finding a colour for a given edge.}
Choose coordinates that separate its $u$'s, order its vertices
arbitrarily and choose an admissible index $\nu$. The required
correction in \eqref{eq:sum} is
\[
                   R=T_\nu(u_1,\ldots,u_r)-\sum_i\alpha_i.
\]
At step $j$, choose two positions $i_j,k_j$ with the same
signature so far, if such a pair remains. Otherwise choose any
two distinct positions. Choose $h_j$ so that
$z=h_j(u_{i_j})-h_j(u_{k_j})\ne0$. With $R_j$ the $j$th block
of $R$, put
\[
           d_j=1-\lambda_j(R_j),\qquad
           c_j=(R_j+d_j\delta_j)/z.
\]
The two translations sum to $c_jz-d_j\delta_j=R_j$ in this block.
At the same time, the two new signature entries differ by
$\lambda_j(c_jz)=1$. Thus the number of distinct partial
signatures increases at each step until it reaches $r$. Earlier
differences persist. After $r-1$ steps all signatures are distinct
and all blocks of the sum are correct. Recording those signatures
in the chosen order produces a colour that covers the edge.

\paragraph{Counting colours.}
The number of records is
\begin{equation}\label{eq:records}
 D B (p^s)_r
       \prod_{j=1}^s\bigl(\lceil eg/m_j\rceil\,r(r-1)p\,|K_j|\bigr).
\end{equation}
The multipliers contribute exactly $\prod_j|K_j|=q^b$.
Since $m_j\ge\lfloor eb/s\rfloor\ge eb/(2s)$, the remaining
factors give the stated bound.
\end{proof}

The constant can be large. For example, if $p=2$, $r=3$,
$g=b=1$ and $e$ is even, the exact count in \eqref{eq:records}
is $55\,296\,Bq$. The feature we need is that the factor multiplying
$Bq^b$ is independent of $e$.

The transfer of DeStefano, Mahon, Simutis and Tait~\cite[Theorem~1]{DMST}
starts from a partite colouring with $O(n^\beta)$ colours and
requires $\beta>r-2$. In our applications $\beta<1$.
Proposition~\ref{prop:transfer} uses the extra structure of
\eqref{eq:sum} to work in this range. Lazebnik and Mubayi
\cite[Section~5]{LM} gave decompositions of complete hypergraphs
under symmetry hypotheses. Here $T_\nu$ may depend on the order
of all its arguments.

\subsection{Using a central coordinate}

The two pieces of group structure below have different roles.
One locates the product in a translate of $S$. The other supplies
the additive label in \eqref{eq:sum}.

\begin{proposition}\label{prop:central}
Let $q=p^e$ with $p$ prime, let $k=\F_q$ and let $H$ be a group
of order $q^a$, where $a\ge2$. Suppose $\pi:H\to(k,+)$ is a
homomorphism taking $S\subset H$ bijectively onto $k$, and
$\ker\pi$ contains a subgroup $Z$ central in $H$ and isomorphic
to $(k,+)$. If $\Gph(H,S)$ contains no $F$, where $F$ has no
isolated vertices, then for $r\ge3$ and
\[
                q\ge(a-1)\binom r2+1,\qquad e\ge r-1,
\]
the complete $r$-graph on $q^a$ vertices admits a colouring with
at most $Cq^{a-1}$ colours and no monochromatic $\sus F$.
Here $C$ is the constant in Proposition~\ref{prop:transfer}
with $g=a-1$ and $b=1$.
\end{proposition}

\begin{proof}
Identify $H/Z$ with $k^{a-1}$ by any bijection. Choose a section
$\tau:H/Z\to H$ and an isomorphism $\zeta:(k,+)\to Z$.
Each group element is uniquely $\tau(u)\zeta(\alpha)$. Put
$K=\ker\pi$ and use bars for images in $H/Z$.

The sets $\bar S\nu$ with $\nu\in K/Z$ partition $H/Z$.
Indeed, the homomorphism induced by $\pi$ first determines a
unique $s\in S$ with the required image. Left multiplication by
$\bar s^{-1}$ then determines $\nu$. There are $B=q^{a-2}$
indices. Fix a lift $\widehat\nu\in K$ for each one.

An ordered tuple is admissible for $\nu$ when its product in $H/Z$
belongs to $\bar S\nu$. For such a tuple define $T_\nu$ by
\[
             \tau(u_1)\cdots\tau(u_r)
                     =s\widehat\nu\,\zeta(-T_\nu(u_1,\ldots,u_r)).
\]
The choice of $s$ just described and the isomorphism $\zeta$
give existence and uniqueness. Since $Z$ is central, the label
equation \eqref{eq:sum} says precisely that the product of the
$r$ group elements belongs to $S\widehat\nu$. Multiplying the
last variable on the right by $\widehat\nu^{-1}$ identifies this
system with \eqref{eq:product}. Proposition~\ref{prop:product}
excludes $\sus F$, so Proposition~\ref{prop:transfer} gives
$CBq=Cq^{a-1}$ colours.
\end{proof}

The coordinate changes in the transfer act on the parameters of a
vertex. No compatibility between those changes and multiplication
in $H$ is needed.

\section{A matrix model for the general bound}\label{sec:mat}

Lazebnik and Ustimenko~\cite{LU93,LU95} constructed the graphs
$D(k,q)$. By passing to components, Lazebnik, Ustimenko and
Woldar~\cite[Theorem~3.2]{LUW} obtained the graph parameters
needed here. We describe the components using matrices so that
the two maps required by Proposition~\ref{prop:central} are
visible. The degree of a trace then gives a short proof of the
girth bound. For a different short proof see Taranchuk~\cite{Tar}.
Appendix~\ref{sec:coords} gives the coordinate identification.

\subsection{The group and the curve}

In this section $\ell\ge3$ and $k=\F_q$. For $j\ge2$ let $G_j$
be the subgroup of $\SL_2(k[t]/(t^j))$ consisting of matrices
\[
  \begin{pmatrix} A & B\\ C & D\end{pmatrix}
         \equiv\begin{pmatrix}1 & B(0)\\0 & 1\end{pmatrix}\pmod t.
\]
We may choose $A,B,C$ freely subject to the displayed congruence.
The entry $D=(1+BC)/A$ is then determined, so $|G_j|=q^{3j-2}$.
Write $E_{ij}$ for a matrix unit. Use the group
\[
 G=
 \begin{cases}
 G_m &\text{if }\ell=2m-1,\\
 G_{m+1}/\{I+ct^mE_{12}:c\in k\} &\text{if }\ell=2m.
 \end{cases}
\]
In the second case the subgroup is central because every reduction
modulo $t$ commutes with $E_{12}$. The quotient forgets just the
coefficient of $t^m$ in the upper right entry.

Write $B_i,C_i$ for the coefficients of $t^i$ in $B,C$.
Under multiplication both $B_0$ and $C_1$ add, and both survive
the quotient. The homomorphism $\chi=B_0+C_1$ is onto, as one
sees on upper unitriangular matrices. Its kernel $H$ has order
\[
 |H|=
 \begin{cases}
 q^{3m-3}&\text{if }\ell=2m-1,\\
 q^{3m-1}&\text{if }\ell=2m,
 \end{cases}
 \qquad\text{that is,}\quad |H|=q^{\lceil3(\ell-1)/2\rceil}.
\]
We use two types of elementary matrices and their products
\[
    U(x)=I+xE_{12},\qquad L(y)=I+tyE_{21},\qquad
    s(x)=U(x)L(-x).
\]
The set $S=\{s(x):x\in k\}$ lies in $H$, and the homomorphism
$\pi=B_0$ on $H$ satisfies $\pi(s(x))=x$.

\subsection{Why short cycles are impossible}

A cycle would give a polynomial word close to the identity at
$t=0$. Its trace is closer still, since the first-order change in
the trace vanishes at the identity in determinant one.

\begin{lemma}\label{lem:trace}
For the matrix group $H$ and set $S$ above, the graph
$\Gph(H,S)$ has no cyclically nonbacktracking closed walk of
length at most $2\ell$.
\end{lemma}

\begin{proof}
Suppose that such a walk has length $2h$. Give each edge $xy$
its label $xy\in S$, with $x$ in the first class. Two consecutive
labels differ, including at the closing vertex, since fixing one
endpoint and the label determines the other endpoint.

Write the labels in cyclic order as $s(z_1),\ldots,s(z_{2h})$,
starting in the first class. The alternating word
\[
             M=s(z_1)s(z_2)^{-1}\cdots
                     s(z_{2h-1})s(z_{2h})^{-1}
\]
is the identity in $G$. The product telescopes because
$(x_i y_i)(x_{i+1}y_i)^{-1}=x_i x_{i+1}^{-1}$ at the intermediate
vertex $y_i$.

Now form the same word over the polynomial ring $k[t]$, before
any reduction. Using
$s(x)s(y)^{-1}=U(x)L(y-x)U(-y)$ and cycling the last upper
factor to the front inside the trace gives
\[
        \tr M=\tr\prod_{i=1}^h U(\alpha_i)L(\beta_i),\qquad
        \alpha_i=z_{2i-1}-z_{2i-2},\qquad
        \beta_i=z_{2i}-z_{2i-1},
\]
with $z_0=z_{2h}$. None of these differences vanishes.
The factor
\[
         U(\alpha)L(\beta)=
         \begin{pmatrix}1+t\alpha\beta&\alpha\\ t\beta&1\end{pmatrix}
\]
has degree one. Its leading matrix has zero second column and
upper left entry $\alpha\beta$. Thus $\tr M-2$ has degree exactly
$h$, with leading coefficient $\prod_i\alpha_i\beta_i$.

On the other hand, $\det M=1$ gives
\[
                           \tr M-2=-\det(M-I).
\]
For $\ell=2m-1$ all entries of $M-I$ are divisible by $t^m$.
For $\ell=2m$ the upper right entry is divisible by $t^m$
and the other three by $t^{m+1}$. In both cases $t^{\ell+1}$
divides the determinant. This contradicts $h\le\ell$.
\end{proof}

\subsection{The central subgroup}

For odd $\ell=2m-1$ take $Z=\{I+ct^{m-1}E_{12}:c\in k\}$.
For even $\ell=2m$ take the images of
\[
                           I+ct^m\operatorname{diag}(1,-1).
\]
In the odd case centrality follows by reduction modulo $t$.
In the even case commuting the diagonal term past a matrix
changes only the upper right coefficient of degree $m$, which
the quotient forgets. In both cases the parameter $c$ adds,
the subgroup lies in $\ker\pi\subset H$, and $|Z|=q$. This
verifies all the group hypotheses in arbitrary characteristic.
No generation assumption on $S$ enters the argument.

\section{The Wenger graphs}\label{sec:wenger}

For $\ell=5$ the matrix group has order $q^6$, whereas we need
$q^5$. The Wenger graphs~\cite{Wenger} give the smaller group.
We treat $\ell=2,3,5$ together, using the monomial coordinates
of Lazebnik and Viglione~\cite{LV02}, as in
\cite[Section~4.4, equation~(8)]{LW}.

Put $m=\ell-1$ and $P(t)=(t,t^2,\ldots,t^m)^{\mathsf T}$.
Over $k=\F_q$, the two classes have vertices $(s,U)$ and $(t,V)$
with $s,t\in k$ and $U,V\in k^m$. The incidence condition is
\begin{equation}\label{eq:wenger}
                             U+V=sP(t).
\end{equation}

\begin{lemma}\label{lem:wenger}
For $\ell\in\{2,3,5\}$ the graph in \eqref{eq:wenger} contains
no $C_{2\ell}$ over any finite field.
\end{lemma}

\begin{proof}
Suppose the successive first-class vertices of a cycle are
$(s_i,U_i)$ and the intermediate vertices are $(t_i,V_i)$,
with cyclic indices $1\le i\le\ell$. Consecutive $s_i$'s are
distinct, as are consecutive $t_i$'s, since either first scalar
and an incident vertex determine the other vertex.
Subtract the two equations at each $(t_i,V_i)$ and add. Including
the telescoping equation for the scalars gives
\[
                     \sum_i(s_i-s_{i+1})t_i^j=0
                              \qquad(0\le j<\ell).
\]
Group equal values of $t_i$. The Vandermonde matrix on the
distinct values has full column rank, so the coefficients in
each group sum to zero. Each value must therefore occur at least
twice. For $\ell=2$ this contradicts distinctness. For $\ell=3,5$
it would give a proper colouring of an odd cycle with at most
two colours.
\end{proof}

We now exhibit the regular action needed for the same transfer as
in Section~\ref{sec:mat}. Translation in $t$ acts on the monomials
by a lower triangular matrix $R_a$ with diagonal entries one,
defined by the polynomial identity
\[
                       P(t+a)=R_a P(t)+P(a).
\]
For $a\in k$ and $d\in k^m$, act on the two classes by
\begin{align*}
 (s,U)&\longmapsto (s-a,\ R_aU+sP(a)+d),\\
 (t,V)&\longmapsto (t+a,\ R_aV-aP(t+a)-d).
\end{align*}
The difference between the two sides of \eqref{eq:wenger} is
multiplied by $R_a$, so these bijections preserve incidence in
both directions. The maps form a group $H$ with multiplication
\[
             (a,d)(b,f)=(a+b,\ d+R_af-bP(a)).
\]
This follows by substitution and $R_aR_b=R_{a+b}$, an identity
of polynomial translations valid even over small fields.

The two origins have images $(-a,d)$ and $(a,-aP(a)-d)$,
respectively. Each image determines $a,d$ uniquely, so the
action is regular on each class. By Lemma~\ref{lem:regular}
the graph is $\Gph(H,S)$, and the line images through the
point origin give $S=\{(a,-aP(a)):a\in k\}$.
The group has order $q^\ell$. The projection $\pi(a,d)=a$
maps $S$ bijectively onto $k$, and translations of the last
coordinate of $d$ form the required central subgroup since every
$R_a$ fixes the last basis vector.

This recovers the extremal orders used by Liu~\cite[Section~4]{Liu}
for $\ell=3,5$ and gives a common route to the two Ramsey
bounds. For $\ell=2$ the colour count gives the order already
implied by the sharper bounds of Lazebnik and Mubayi
\cite[Theorem~2]{LM}.

\section{Using the Terlep--Williford graph for the fourteen-cycle}
\label{sec:tw}

At $\ell=7$ the matrix construction gives $q^9$ vertices in
each class. The Terlep--Williford graph $\TW(q)$~\cite{TW} has
only $q^8$. Terlep and Williford already obtained the graph
exponent $9/8$ and described transitivity on three-edge paths.
For the transfer we need a subgroup acting regularly on each
class, together with a particular central coordinate.

We use the equations and the account of the $C_{14}$ exclusion
in Lazebnik and Wang~\cite[Section~4.7, Theorem~23 and the
paragraph following it]{LW}. The graph over the algebraic
numbers has no $C_{14}$, by the calculation of Terlep and
Williford reported there. Hence we may fix a sufficiently large
prime $p$ and use \emph{all} powers $q=p^e$. Indeed, a cycle is
specified by finitely many integral polynomial equations and
inequalities, with a finite choice of which coordinates witness
distinctness. In each case invert the required product of
differences by an auxiliary variable. A Nullstellensatz identity
over the rationals, after clearing denominators, excludes solutions
over every field outside finitely many characteristics. This is
the only cycle-exclusion input needed in this section.

\subsection{Coordinates adapted to translations}

For the rest of the section $k=\F_q$ has characteristic at least
five. Write a point as $(x,y,a,b,c,d,e,f)$ and a line as
$(m,L,M,N,J,K,R,T)$. In the coordinates of~\cite{LW}, incidence
means
\begin{equation}\label{eq:tw}
\begin{aligned}
 &y+L=xm,\quad a+M=xL,\quad b+N=xM,\quad c+J=xN,\\
 &d+K=yM-2aL+bm,\\
 &e+R=xK+yN-3bL+2cm,\\
 &f+T=2yK-3dL+em.
\end{aligned}
\end{equation}
The scalar $x$ parametrises a line, and a point lies on a unique
line of each slope $m$. To lift affine maps from the $(x,y)$-plane
we replace the last six point coordinates by a column $W$.
The change is triangular, given by
\begin{equation}\label{eq:twchange}
\begin{aligned}
 2W_1&=xy-a,                &6W_2&=2x^2y-ax-b,\\
 12W_3&=3x^3y-ax^2-bx-c,   &6W_4&=2xy^2-2ay-d,\\
 24W_5&=6x^2y^2-4axy-2by-dx-e,\qquad
 &24W_6&=6xy^3-6ay^2-3dy-f.
\end{aligned}
\end{equation}
It has invertible diagonal. On a fixed line, substituting
\eqref{eq:tw} and differentiating with respect to $x$ gives
\[
              W'=\Phi(x,y),\qquad
              \Phi(x,y)=(y,xy,x^2y,y^2,xy^2,y^3)^{\mathsf T}.
\]
Here $y'=m$, $a'=L$, $b'=M$, $c'=N$ and
$d'=2(mM-L^2)$, which give the last two derivatives by
\eqref{eq:tw}. All six restricted polynomials have degree at
most four. Consequently a line is specified by its slope $m$
and its point $(0,\beta,V)$ at $x=0$, and has equations
\[
              y=mx+\beta,\qquad
              W=V+\int_0^x\Phi(t,mt+\beta)\,dt .
\]
The integral denotes the polynomial primitive with constant
term zero. Only division by $1,2,3,4$ is involved.

\subsection{An action regular on both classes}

For $a,b\in k$ consider the plane map
$\gamma(x,y)=(x+a,y+b+ax)$. The six entries of $\Phi$ are
precisely the monomials of total degree at most three containing
$y$. There is thus a unique decomposition of polynomials
\[
    \Phi(\gamma(x,y))=M_\gamma\Phi(x,y)+P_\gamma(x),\qquad
    H_\gamma(x)=\int_0^x P_\gamma(t)\,dt.
\]
In the given order $M_\gamma$ is lower triangular with ones on
the diagonal. Lift the map, for each $w\in k^6$, by
\begin{equation}\label{eq:lift}
  (x,y,W)\longmapsto
       \bigl(x+a,y+b+ax,\ M_\gamma W+H_\gamma(x)+w\bigr).
\end{equation}
Differentiation along a line shows that its image has the
required derivative. The new abscissa is $x+a$, so evaluation
at $x=-a$ gives the new intercept data. Explicitly the line map
is
\[
 \begin{aligned}
 m'&=m+a,\qquad \beta'=\beta+b-a(m+a),\\
 V'&=M_\gamma\left(V+\int_0^{-a}\Phi(t,mt+\beta)\,dt\right)
                       +H_\gamma(-a)+w.
 \end{aligned}
\]
This is bijective, since we can recover $m,\beta$ and then $V$.
The point map is bijective too, and each line maps onto its image
line as $x+a$ runs over $k$. Incidence is therefore preserved
in both directions.

The maps form a group $H$. On the plane the product has parameters
$(a+a',b+b'+aa')$. The matrices multiply by uniqueness of the
polynomial decomposition. In a composition the two primitives
combine to give the primitive of the composite up to a constant,
which is absorbed by $w$. This gives closure, and the finite
family consists of bijections and contains the identity.

The point origin maps to $(a,b,w)$. The line with data
$(m,\beta,V)=(0,0,0)$ maps to
$(a,b-a^2,H_\gamma(-a)+w)$. Each image parametrises its entire
class bijectively, so the group has order $q^8$ and acts
regularly on both classes. Apply Lemma~\ref{lem:regular} at these
origins. The homomorphism $\pi$ taking a transformation to $a$
reads the slope of the image line, so it is bijective on $S$.
Translations in the last coordinate of $W$ lie in $\ker\pi$ and
are central since $M_\gamma$ fixes the last basis vector.
This supplies the group required by Proposition~\ref{prop:central}.

\section{Choosing the field size}\label{sec:finish}

\begin{proof}[Proof of Theorems~\ref{thm:turan} and~\ref{thm:ramsey}]
For $\ell=2,3,5$ take the group of Section~\ref{sec:wenger}.
For $\ell=7$ take the group of Section~\ref{sec:tw}, fixing one
sufficiently large prime. For the other values use
Section~\ref{sec:mat}. Outside Section~\ref{sec:tw} any fixed
prime will do. Thus for all sufficiently large powers $q$ of
one fixed prime we have a group $H$ of order $q^{a_\ell}$ and
a set $S$ of size $q$ for which $\Gph(H,S)$ is $C_{2\ell}$-free.

Choose the largest such power with $r q^{a_\ell}\le n$.
Then $q^{a_\ell}=\Theta(n)$. Proposition~\ref{prop:product}
gives $q^{1+a_\ell(r-1)}$ edges, and adding isolated vertices
proves Theorem~\ref{thm:turan}.

For the Ramsey bound use Proposition~\ref{prop:central}, now
choosing the largest such power with $Cq^{a_\ell-1}\le c$.
The conditions on $q$ and $e$ hold for large $c$.
Consecutive powers have fixed ratio, so the resulting colouring
has $\Theta(c^{a_\ell/(a_\ell-1)})$ vertices. This proves
Theorem~\ref{thm:ramsey}.
\end{proof}

For $C_8$ and for $\ell\ge6$ there is still a gap between
$a_\ell$ and $\ell$. In particular, the improvement for
$C_{14}$ concerns the simultaneous constraints in the hypergraph
links. The underlying graph exponent remains $9/8$.

\appendix
\section{Which Lazebnik--Ustimenko graph occurs?}\label{sec:coords}

We give the identification explicitly since the whole group
in Section~\ref{sec:mat} can give a disconnected graph.
Group descriptions of these graphs have a long history.
The Lie-theoretic background is discussed by Ustimenko and
Woldar~\cite{UW} and Woldar~\cite{Woldar}. Ustimenko~\cite{Ust}
gave a coset description of the component. See also
Graham~\cite[Section~1.2]{Graham} on the earlier group actions.
Here we need the particular product test, the homomorphism
$\pi$ and a central subgroup for the transfer.

\begin{proposition}\label{prop:identify}
For the matrix model of Section~\ref{sec:mat}, let $d=2\ell-3$.
The graph $\Gph(H,S)$ is isomorphic to a union of components
of $D(d,q)$ including the component of the zero edge.
For $q>4$ it is isomorphic to a single component $CD(d,q)$.
\end{proposition}

\begin{proof}
Use the coordinates of Cheng, Chen and Tang~\cite{CCT},
as presented by Xu, Cheng and Tang~\cite[equation~(1)]{XCT}.
In their graph $\Lambda_{d,q}\cong D(d,q)$, write the point
and line as $(l_0,\ldots,l_d)$ and $(r_0,\ldots,r_d)$,
respectively. They satisfy $l_1=l_2$ and $r_1=0$.
Adjacency means that for $2\le i\le d$,
\begin{equation}\label{eq:tang}
        l_i+r_i=
        \begin{cases}
           r_0l_{i-2}&\text{if } i\equiv2,3\pmod4,\\
           l_0r_{i-2}&\text{if } i\equiv0,1\pmod4.
        \end{cases}
\end{equation}

First regard an element $M\in G$ as an edge. Its endpoints are
the cosets $M U(k)$ and $M L(k)$, where $U(k),L(k)$ are the
two elementary subgroups. Each coset has a unique representative
in $H$ since $\chi$ restricts to a bijection on either subgroup.
With $z=\chi(M)$, label the endpoints by
\[
                 x=(M U(-z))^{-1},\qquad y=M L(-z).
\]
Their product is $U(z)L(-z)=s(z)$. Conversely, $xy=s(z)$ gives
the unique edge $M=x^{-1}U(z)$. This is exactly $\Gph(H,S)$.

Write $A_i,B_i,C_i,D_i$ for the entry coefficients of $M$.
Assign $r_0=B_0$, $r_1=0$ and, for $j\ge0$ retaining just
indices at most $d$, assign
\begin{equation}\label{eq:extract}
       l_{4j}=C_{j+1},\qquad l_{4j+1}=A_{j+1},\qquad
       r_{4j+2}=D_{j+1},\qquad r_{4j+3}=B_{j+1}.
\end{equation}
Complete the remaining coordinates by \eqref{eq:tang}.
The coefficient of $t$ in the determinant gives
$A_1=B_0C_1-D_1$, so $l_1=l_2$ as required. The edge determines
$M$. For $\ell=2m-1$ the last four entries specified by
\eqref{eq:extract} are $C_{m-1},A_{m-1},D_{m-1},B_{m-1}$.
This accounts for every coefficient through degree $m-1$.
For $\ell=2m$ the last two entries are $l_{4m-4}=C_m$ and
$l_{4m-3}=A_m$. The determinant fixes $D_m$ and the quotient
discards $B_m$.

It remains to check the vertices. Right multiplication by
$U(h)$ adds $h$ times the first column to the second and
increases $r_0$ by $h$. Thus it preserves the $l_i$ in
\eqref{eq:extract} and the differences
$r_0l_{i-2}-r_i$ in \eqref{eq:tang}. As $h$ varies, the
resulting edges exhaust the $q$ neighbours of that point.
Right multiplication by $L(h)$ adds $th$ times the second column
to the first and increases $l_0$ by $h$. It preserves the
$r_i$ in \eqref{eq:extract} and the differences $l_0r_{i-2}-l_i$,
giving all neighbours of the line. If two different cosets on
the same side gave the same vertex, each edge at that vertex
would have a preimage in each coset, contradicting injectivity.
The image is therefore a union of components. The identity
matrix gives the zero edge.

For $q>4$, each component has $q^{d-\lfloor(d+2)/4\rfloor+1}$
vertices in each class by the component counts of
Lazebnik, Ustimenko and Woldar~\cite{LUW96} and Lazebnik and
Viglione~\cite{LV04}, see also~\cite[Theorem~64]{LW}.
This is $q^{\lceil3(\ell-1)/2\rceil}=|H|$, as claimed.
\end{proof}

The walk polynomials in~\cite[Section~2]{XCT} occur in the
same matrices. For example, in the upper left entry of
$\prod_{i=1}^h U(u_i)L(v_i)$ the coefficient of $t^{h-s}$
is $\rho_s(u_1,v_1,\ldots,u_h,v_h)$.
Indeed, a product contributing to that entry selects an alternating
subsequence starting with an upper and ending with a lower
off-diagonal entry, or selects the empty subsequence. The omitted
variables form runs of even length, so each run is uniquely tiled
by deleted adjacent pairs. This is the defining sum for $\rho_s$.
The trace argument uses the top coefficient and the determinant
at the same time.

\section*{Verification and disclosure}

The accompanying Lean formalization proves the product construction
for ordered tuples, including the exclusion of arbitrary copies
of the suspension. It proves Propositions~\ref{prop:transfer} and
\ref{prop:central} for colourings of all unordered $r$-sets,
with the stated colour counts. It also verifies the trace
argument for alternating matrix words. The identification with
the graph families, the verification of the group hypotheses
in each family and the asymptotic deductions use the arguments
in the text. The fourteen-cycle input is the published result
discussed in Section~\ref{sec:tw}.

A separate script tests small instances of the constructions.
The proofs do not depend on these tests.

\medskip
\noindent The author used AI in the research, Lean formalization, verification and writing of this work.

\end{document}